\documentclass[runningheads,envcountsame,orivec,a4paper]{llncs}
\usepackage[a4paper,hmargin=25mm,vmargin=22mm]{geometry}
\usepackage{amsmath,amssymb,mathtools,booktabs}
\usepackage[hidelinks,bookmarksdepth=2,hypertexnames=false]{hyperref}
\newcommand{\plainbound}{(3/2 - eps)\string^\string{n/2 + o(n)\string}}
\hypersetup{pdftitle={Solving SVP and CVP heuristically in time \plainbound},
 pdfauthor={Thijs Laarhoven},
 pdfsubject={Classical heuristic algorithms for the Euclidean shortest and closest vector problems}}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\one}{\mathbf 1}
\newcommand{\rk}{\widetilde{\mathrm R}}

\newcommand{\bd}{\kappa}
\newcommand{\poly}{\operatorname{poly}}

\newcommand{\ee}{\mathrm e}
\begin{document}
\title{Solving SVP and CVP heuristically in time \texorpdfstring{$(3/2-\varepsilon)^{n/2+o(n)}$}{\plainbound}}
\titlerunning{Solving SVP and CVP heuristically in time \texorpdfstring{$(3/2-\varepsilon)^{n/2+o(n)}$}{\plainbound}}
\author{Thijs Laarhoven}
\authorrunning{T. Laarhoven}
\institute{16 December 2026}
\maketitle
\begin{abstract}
We give classical heuristic algorithms for Euclidean SVP and
single-target exact CVP with expected running time
$O((3/2-\varepsilon)^{n/2})$ for $\varepsilon=2^{-8662}$.
The bound assumes recent results on the asymptotic spectrum of
tensors and explicit hypotheses on the sieve lists.
Both algorithms use the same search for pairs of unit vectors
with inner product just above $1/2$. We exploit the diagonal
structure of two tensors and use weighted Fermat points to
bound their asymptotic rank. Overlapping spherical labels reduce
the number of trials. Refining groups in stages allows us to
control the search cost using only an upper bound on the number
of input pairs at each angle. For CVP we apply this search to
the union of a lattice list and a translated list. The gain
in the exponent is strictly positive but far too small for
practical use.
\end{abstract}
\noindent\hspace*{1cm}%
\begin{minipage}{\dimexpr\linewidth-2cm\relax}
\small
\textbf{AI disclosure.} ChatGPT developed and wrote this argument.
This research draft and its use of recent preprints require independent review.
\end{minipage}\par

\section{Result and overview}
Write $\ell=\tfrac12\log(4/3)$ and $\bd=\tfrac12\log(3/2)$.
All logs are binary unless written $\ln$. Take $N=2^{\ell n+o(n)}$
unit vectors $x_i$ in $\R^n$. We seek all pairs with inner product in
$[1/2+c_1/n,1/2+c_2/n]$ for fixed $0<c_1<c_2$. Our only statistical
condition for this search is the following upper bound on the
number of ordered pairs, uniformly for $0\le a\le0.51$.
\begin{equation}\label{hist}
 \#\{i\ne j:\ip{x_i}{x_j}\ge a\}
 \le N^2(1-a^2)^{n/2}2^{o(n)} .
\end{equation}
For random lists it suffices to bound the expectation of the left
side. Independent uniform points satisfy this by the sphere density.
This condition concerns the input before filtering.
We count real arithmetic operations including square roots and comparisons,
with fixed constants and standard Gaussian randomness, as in the spherical search model of
\cite{bdgl,gh}. We use the spectral results specified in Section~\ref{rank}.

\begin{theorem}\label{main}
Subject to these spectral results, the spherical problem above can be
solved with high probability in expected time
\[
  2^{(\bd-\Delta_2)n+o(n)},\qquad
  \Delta_2=\frac{0.000101\,b}{B}>2^{-8663},\qquad
  b=\frac{2.718282\,BR}{J}\,2^{-R}.
\]
Here $R=8653$, $J=2364.9423406$ and $B=3568.8344657$.
Under the list assumptions in Section~\ref{outer}, the same exponent
applies to a classical heuristic algorithm for Euclidean SVP.
A one-stage variant in Section~\ref{variant} gives a saving larger
than $2^{-8678}$ with a uniform error bound for each list of small residual
pair correlations.
\end{theorem}

\paragraph{The time bound in the title.}
Corollary~\ref{cor:cvp} gives the same exponent for one exact CVP
instance, including initialization. We use $\Delta_2$ for the
saving in the binary exponent and $\varepsilon$ for the decrement
in the base. Indeed,
\[
  2^{(\bd-\Delta_2)n}
  = (3/2-\varepsilon_*)^{n/2},\qquad
  \varepsilon_*=\tfrac32(1-2^{-2\Delta_2})>2^{-8662}.
\]
The inequality follows by substituting $2^{-8663}$ for $\Delta_2$
and using $1-\ee^{-x}\ge x-x^2/2$ at $x=2(\ln 2)2^{-8663}$.
Choosing $\varepsilon=2^{-8662}<\varepsilon_*$ absorbs the
$2^{o(n)}$ factor in both running times.

\paragraph{Where the saving comes from.}
In the outer filtering scheme of Gao--Hu \cite{gh}, a bucket with
expected size $2^{bn+o(n)}$ has residual target correlation close to
$1/3$. The filter count drops by $3b/2+O(b^2)$ in the exponent.
A bucket test with exponent strictly below $3/2$ can use this margin.
Our test works with the upper bound $\omega\le9/4$.

We group the left points into rows and the right points into
columns. Each output is a signed sum of weighted pairs, with
weights evaluated using a tensor contraction in the spirit of
\cite{az}. Each group label predicts a direction for the opposite
point, giving two multiplicative weights. A third factor is an
inner product. We use three refinements.
\begin{enumerate}
\item Distribute a label to three sites at a cost bounded by the
half-perimeter. A weighted Fermat point then replaces a point on
a side. An estimate for its distance from the opposite site
gives a saving of order $D^2/A$, where $A$ is the label rate
and $D$ is the log feature dimension per unit.
\item Keep atypically long projections, and assign each point to
all its matching labels. A covering of pairs pays for the desired
angular alignment in the label rate instead of the repetition rate.
\item If a bucket tests positive, give each group an additional
random subdivision and repeat. The cost of the next stage rises
by the same factor as the total squared weight needed to justify
it. This removes a potential need for a concentration assumption
at individual list entries. Alternatively, compress Chebyshev
features after aggregation and use a single stage.
\end{enumerate}
Appendix~\ref{xybound} bounds the gain from replacing only the
independent inner kernel in a specified comparison. The first
two changes above lie outside that comparison.

\section{Parameters and the spherical kernel}\label{params}
The constants below are exact. A rate is a logarithm divided by
$t$ for one copy, or by $w=tm$ for $m$ copies.
\begin{center}
\setlength{\tabcolsep}{7pt}\begin{tabular}{@{}lll@{}}
\toprule
Symbol & Value & Meaning\\
\midrule
$R$ & $8653$ & Bits per inner degree, up to rounding\\
$L,E$ & $2378,\ 0.0021511$ & Cap exponent and redundancy\\
$A,J$ & $L+E,\ 2364.9423406$ & Group label and inner dimension rates\\
$B$ & $L+J/2+8.3632954$ & Bucket input rate\\
$H$ & $J/2+8.3353699$ & Group capacity rate\\
$v,D$ & $1639,\ 12.12173521$ & Dimension ratio and feature rate bound\\
$u,r_0,s_0$ & $1.004868,\ 0.336563,\ 0.313702$ & Target projection parameters\\
$\lambda$ & $4\sqrt b$ & Exceptional correlation threshold\\
\bottomrule
\end{tabular}
\end{center}
Choose a sufficiently large, fixed integer $t$ divisible by $10^7 R$,
and put $d=vt$, $q=2^{At}$.
The limit in $t$ below only selects a finite tensor, code and
collection of constants. We then let $n$ tend to infinity.

\paragraph{A code covering pairs.}
Set
\[
 z_0=\sqrt{1-2^{-2L/v}},\qquad
 e_0=\frac{s_0-z_0r_0}{\sqrt{(1-z_0^2)(1-r_0^2)}},\qquad
 E_0=-\frac v2\log(1-e_0^2).
\]
Here $E_0=0.0021510287\ldots<E$. Choose $q$ centers $u_i$ on
$S^{d-1}$. A direction gets \emph{every} label $i$ with dot
product at least $z_0$. Each such cap has measure $2^{-Lt+o(t)}$.

For all sufficiently large $t$ one can fix the centers so that
every ordered pair $X,Y$ of unit directions with
$|\ip X Y-r_0|\le t^{-1/4}$ has a label $i$ of $X$ for which
$\ip{u_i}{Y}\ge s_0$. To see this take a Euclidean
$\nu$-net on the sphere, $\nu=t^{-1/3}$, of size at most
$(1+2/\nu)^d$ by packing. For a net pair within $2t^{-1/4}$
of the desired inner product, require that a uniform random
center have dot products in $[z_0+\nu,z_0+2\nu]$ and
$[s_0+\nu,s_0+2\nu]$, respectively. In orthonormal coordinates
in their plane the density is proportional to
$(1-a^2-b^2)^{(d-4)/2}$. The change to dot products has determinant
bounded away from zero. The base tends uniformly to
\[
 1-z_0^2-\frac{(s_0-r_0 z_0)^2}{1-r_0^2}
       =(1-z_0^2)(1-e_0^2).
\]
Thus one center succeeds with probability
$2^{-(L+E_0+o(1))t}$. The failure probability for $q$ independent
centers is doubly exponentially small in $t$, sufficient for all
net pairs. Rounding both directions to the net proves the claim.
Use this one fixed code in all blocks, for both roles and in every
attempt. There is no independence assumption on the overlapping
labels.

\paragraph{Harmonic.}
For a pair of unit directions let $s$ be their inner product.
In dimension $d$ put $P_0=1$, $P_1(s)=s$, and
\begin{equation}\label{poly}
 (d-2+j)P_{j+1}(s)=(d-2+2j)sP_j(s)-jP_{j-1}(s).
\end{equation}
Set $F=\binom{d+t-1}{t}$ and
$N_t=F-\binom{d+t-3}{t-2}$. The normalized weight is
$K_i(v)=\sqrt{N_t}P_t(\ip{u_i}{v})$.
For uniform $v\in S^{d-1}$ we have
\begin{equation}\label{K}
 \E K_i(v)^2=1,\qquad |K_i(v)|\le\sqrt{N_t},\qquad
 K_i(v)=\sum_{a=1}^F c_{ia} f_a(v)
\end{equation}
where $f_a$ are the homogeneous monomials of degree $t$.

Here is a verification. For $u=u_i$ let $w$ be uniform on the
unit sphere of $u^\perp$. The expectation of
$\ip{u+\mathrm i w}{v}^{j}$ over $w$ equals $P_j(s)$, using
the bilinear extension of the inner product.
Indeed, write the linear form as $A=s+\mathrm i\sqrt{1-s^2}\,U$
where $U$ is one coordinate on $S^{d-2}$. Integrating its density gives
$\E[U f(U)]=\E[(1-U^2)f'(U)]/(d-2)$.
Use $(1-s^2)(1-U^2)=1-2sA+A^2$ to obtain \eqref{poly}.
This representation gives the monomial expansion and $|P_j|\le1$.
For independent $w,w'$ the two complex vectors $u+\mathrm i w$ and
$u+\mathrm i w'$ have zero bilinear square. In the Gaussian pairing
formula only cross pairings survive. Dividing by the $2t$-th radial
moment of a standard Gaussian gives
\[
 \E_v P_t(\ip{u}{v})^2=
 \frac{t!\,\E(1-\ip{w}{w'})^t}{d(d+2)\cdots(d+2t-2)}
 =\frac{1}{N_t}.
\]
For the last equality $(1-\ip{w}{w'})/2$ has the symmetric beta law
with both parameters $(d-2)/2$, by the sphere coordinate density.

By Stirling's formula, $\log F/t$ and $\log N_t/t$ tend to
$(v+1)\log(v+1)-v\log v=12.12173520491\ldots$.
In particular $12.12173520\le\log N_t/t\le\log F/t\le D$ for large $t$.

\paragraph{Directional gain.}
Write $s_-=0.313701999$, $a_0=0.3117$ and
$\beta=(1/a_0-s_-)/v$. For $s\ge s_-$ the ratios
$R_j=P_j(s)/P_{j-1}(s)$ up to $j=t$ are at least $a_0$.
Indeed $s_--1/(va_0)>a_0$ and
\[
 R_{j+1}=s-\frac{j}{d-2+j}(1/R_j-s).
\]
In particular $R_j\ge s_--\beta j/t-O(t^{-1})$ uniformly.
Substitute this bound once more, using
$1/(s_--\beta x)\le 1/s_-+\beta x/[s_-(s_--\beta)]$ on $[0,1]$.
With $x=j/t$ this gives
\[
 R_{j+1}\ge s_-(1-c_1' x-c_2' x^2)-O(t^{-1}),\qquad
 c_1'=\frac{1/s_-^2-1}{v},\quad
 c_2'=\frac{\beta}{v s_-^2(s_--\beta)} .
\]
Put $c'=c_1'+c_2'<1$. Integrate the log lower bound as a
Riemann sum, applying $\ln(1-y)\ge-y-y^2/(2(1-c'))$ for $0\le y\le c'$
and $y^2\le (c'x)^2$. Define
\[
 \log\xi=\log s_--\frac{c_1'/2+c_2'/3+(c')^2/[6(1-c')]}{\ln2}.
\]
It follows that
\begin{equation}\label{targetK}
 \frac1t\log K_i(y)\ge
 \frac{12.12173520}{2}+\log\xi-o_t(1),\qquad \ip{u_i}{y}\ge s_- .
\end{equation}

\section{An improved price for the two coefficient tensors}\label{rank}

Let $S=\sum_{i,a}c_{ia}X_iY_aZ_i$, let $S^{\rm op}$ exchange
$X,Y$, and write $E_{XY}(l)$ for a shared index of length $l$ on
$X,Y$, with trivial $Z$ leg. Use the fixed tensor
\[
 U=S\otimes S^{\rm op}\otimes E_{XY}(2^{Jt}).
\]
Its input dimensions are $qF2^{Jt}$ and its output dimension is
$q^2$. The diagonal structure of the $X,Z$ dependence in $S$ will
be used in addition to the three local dimensions.

\begin{lemma}\label{price}
For real asymptotic tensor rank,
\[
 \frac{\log\rk(U)}{t}\le \frac34(2A+J)+12.4788742 .
\]
\end{lemma}

\subsection{External results and the diagonal structure}
We detail the inputs to the proof. Strassen duality identifies log
asymptotic rank with the maximum of $\log\phi$ over normalized
spectral points. We use \cite[Lemmas 3.1--3.2 and Theorems 3.15,
3.23]{zhou} and the spectral extension in \cite[Theorem 4.3]{geom}.
We assume (H1), (H2), (H5), (H6) and (H9) of \cite{tomar}, including
the Euclidean patch law, and use Proposition 4.5 and Lemma 5.4 there.
These inputs suffice over the reals. Alternatively a complex rank
decomposition for a power of a real tensor gives a real one by taking
real parts at a factor at most four, independent of the power.

Fix a spectral point. The legs are sites of a complete CAT(0)
spectral space. Write $d$ for its metric locally in this section,
and $\Delta(P,Q,V)$ for the log price of a bit shared by three
sites. Two sites sharing an index of length $l$ pay their distance
times $\log l$. Log prices add on tensor products and cannot
increase under local linear maps. Put
\[
 x=d(X,Y),\quad y=d(Y,Z),\quad z=d(X,Z),\qquad
 \eta=9/4-x-y-z .
\]
The three distances lie in $[0,1]$, $\Delta(X,Y,Z)=1$, and
$\sum_{i<j} a_i a_j d(i,j)\le(\sum_i a_i)^2/4$ for $a_i\ge0$.
In particular $\eta\ge0$. If $\eta\le1/4$, testing the all-ones
vector with one entry changed to $1\pm2\sqrt\eta$ gives
\begin{equation}\label{balanced}
 |x-3/4|,\ |y-3/4|,\ |z-3/4|\le w_0:=\sqrt\eta+\eta .
\end{equation}
For $\eta=0$ take arbitrarily small perturbations.

For any three sites,
\begin{equation}\label{diagcost}
 2\Delta(P,Q,V)\le d(P,Q)+d(P,V)+d(Q,V).
\end{equation}
Here is a short proof. For the matrix multiplication tensor
$\sum_{i,j,k=1}^m X_{ij}Y_{jk}Z_{ki}$ choose a sum $c=i+j+k$
attained by at least $m^2/3$ triples. Give each term weight
$(i+j+k-c)^2$. This weight splits into three integer weights
depending on the respective visible pairs. Scale each variable by
the formal parameter to the corresponding power and keep the
constant term. The surviving triples form a diagonal tensor
because any visible pair determines the missing index. For a fixed
$m$, extraction on the $l$-th tensor power needs only $O_m(l)$
evaluations at nonzero real scalars by interpolation. Each evaluation
is a local rescaling, and a sum of $O_m(l)$ such tensors costs
at most $O_m(\log l)$ extra log price by adding a shared label.
Divide by $l$, let $l$ tend to infinity and then let $m$ grow.
This proves~\eqref{diagcost}.

For $S^{\rm op}$ distribute the length-$q$ label to $Y,Z,W$ and
send the $F$-dimensional feature from $X$ to $W$. At $W$ contract
these indices with the table $(c_{ia})$. By~\eqref{diagcost},
the log price divided by $t$ is at most
\begin{equation}\label{Fcost}
 \frac A2\big(y+F_X(2D/A)\big),\qquad
 F_X(e)=\min_W\big\{d(Y,W)+d(Z,W)+e\,d(X,W)\big\}.
\end{equation}
One may minimize in the closed convex hull of $X,Y,Z$ by metric
projection. The minimum exists by \cite[Lemma 3.1]{tomar}.
The factor $1/2$ on the excess of the two distances over $y$
is the benefit of the diagonal representation. Use $F_Y$ with
$y,z$ exchanged for $S$.

\subsection{A bound on the side}
We first recall the comparison implicit in Tomar's side estimate.
If $Q$ is interior to $[Y,Z]$ and $d(Y,Z)=y$, set
$\theta=d(Y,Q)/y$. There are comparison lengths $a_1\le x$ and
$a_2\le z$ satisfying
\begin{equation}\label{stewart}
 a_1+a_2\le 2-y,\qquad
 d(X,Q)^2=(1-\theta)a_1^2+\theta a_2^2-\theta(1-\theta)y^2 .
\end{equation}
Indeed, use the Euclidean diagram with the actual distances from
$Q$, the actual angle $\angle YQX$ and its supplement at $Q$.
CAT(0) comparison and $\angle ZQX\ge\pi-\angle YQX$ bound the
two lengths. The sum bound follows by \cite[Lemma 5.4]{tomar}
in a cone configuration of shared-bit price at most one. For the
original space first take the tangent configuration at $Q$ with
weights $(0,1,1)$ by \cite[Proposition 4.5]{tomar}. It preserves
the angles and the distances to $Q$ and has shared-bit price at
most one. If $X=Q$, the assertion holds directly. The identity
is Stewart's theorem in the diagram.

When $\eta<1/4$ put
\[
 c=2-y,\qquad \theta=\frac{c+x-z}{2c},\qquad
 U_X=1-y+\frac{(x+y+z-2)^2}{4}
        -\frac{(x-z)^2}{4}\left(1-\frac{y^2}{c^2}\right).
\]
All sides are positive and $\theta\in(0,1)$. Since $x+z>c$, the
maximum of the quadratic expression in~\eqref{stewart} occurs
at $(x,c-x)$ or $(c-z,z)$. Indeed one can first increase the sum
to $c$ and then use convexity. Our chosen $\theta$ equalizes the
two values, giving $d(X,Q)^2\le U_X$. Thus
\begin{equation}\label{side4}
 F_X(e)\le y+e\sqrt{U_X},\qquad
 U_X\le h_0^2-(y-3/4)-\eta/8+\eta^2/4,\quad h_0=\sqrt{17}/8 .
\end{equation}

\subsection{Moving the auxiliary site off the side}
The following refinement is the main geometric step.
\begin{proposition}\label{weighted}
Let $\eta\le10^{-5}$ and $0\le e\le0.0105$. Then
\[
 F_X(e)\le y+e\left(h_0+\frac{U_X-h_0^2}{2h_0}\right)
              -\frac{e^2}{4h_0}(0.135-2.25w_0).
\]
\end{proposition}
\begin{proof}
Assume $e>0$. By~\eqref{balanced} all sides lie in
$[0.746,0.754]$ and $w_0<0.0032$. Let $W$ minimize $F_X(e)$
and put
\[
 r=d(W,Y),\qquad s=d(W,Z),\qquad h=d(W,X),\qquad
 M=r+s,\quad t_1=r/M .
\]
Interchange $Y,Z$ if necessary to ensure $t_1\ge\theta$.
This leaves $U_X$ unchanged. We have $M\ge y$ and
$0.26160\le U_X\le0.26963$. Thus~\eqref{side4} excludes all three
vertices as minimizers. We will prove
\begin{equation}\label{hdrop}
 h^2\le U_X-(0.135-2.25w_0)e .
\end{equation}
Suppose this fails. Then $h>0.51$, and in fact $h>0.514-w_0$
by $U_X\ge17/64-w_0-\eta/8-w_0^2$.

Use \cite[Proposition 4.5]{tomar} at $W$ with weights $(e,1,1)$.
Denote the images by $X',Y',Z'$ in the tangent cone, at radii
$h,r,s$ respectively. Distances can only decrease and the
shared-bit price is at most one. For every unit direction $v_1$
in its link we have the first variation inequality
\begin{equation}\label{station}
 e\cos\angle(v_1,X')+\cos\angle(v_1,Y')+
                    \cos\angle(v_1,Z')\le0 .
\end{equation}
Here angles are at the cone origin. Taking the direction of $Y'$
gives $\cos\alpha\le0$ for $\alpha=\angle(Y',X')$. Consequently,
with $a=d(X',Y')$,
\[
 r\ge0.496\cdot0.746>0.370,\qquad
 0.63\le\sqrt{r^2+h^2}\le a\le x,\qquad t_1<0.75 .
\]
The last bound uses $r^2\le0.754^2-0.51^2$. Also $\alpha<\pi$
since $r+h>x$. Thus $Y',X'$ span a flat sector.

\paragraph{A second side comparison.}
Choose
\[
 \mu=\frac{2-x+z-y}{2-x+y-z},\qquad
 Q=\frac{\mu Y'+X'}{1+\mu}
\]
in this sector. Apply~\eqref{stewart} inside the tangent cone to
the side $[Y',X']$ at $Q$, with third point $Z'$. This gives
$A_Y\le y$, $A_X\le z$, $A_Y+A_X\le2-a$ and
\[
 \mu A_Y^2+A_X^2=(1+\mu)d(Q,Z')^2+\frac{\mu a^2}{1+\mu}.
\]
In~\eqref{station} take the direction of $Q$. Multiplying by
$(1+\mu)\norm Q$ bounds the projection of $Z'$ onto this
direction. In detail the bound is
\[
 (1+\mu)\norm Q\cos\angle(Q,Z')
 \le -(\mu r+h\cos\alpha)-e(h+\mu r\cos\alpha).
\]
Insert this in the cone cosine law for $d(Q,Z')$. As
$2rh\cos\alpha=r^2+h^2-a^2$, we obtain
\begin{align*}
 \mu A_Y^2+A_X^2\ \ge\
 &\mu M^2+h^2+s^2+\frac{s}{r}(r^2+h^2-a^2)\\
 &+\frac{se}{h}\big(2h^2+\mu(r^2+h^2-a^2)\big).
\end{align*}
Since $a+y+z>2$, convexity again reduces the upper bound on the
left side to the two endpoints. Multiplying by $t_1$ and using
$M\ge y$ gives
\begin{equation}\label{gi}
 h^2\le\max\{g_1(a),g_2(a)\}-e C_* ,
\end{equation}
where, writing $p=t_1$ temporarily,
\begin{align*}
 g_1(a)&=p(2-a-y)^2+(1-p)a^2-p(1-p)y^2,\\
 g_2(a)&=p\big(\mu(2-a-z)^2+z^2-\mu y^2\big)
           +(1-p)a^2-p(1-p)y^2,\\
 C_*&=p(1-p)\frac{M}{h}\big(2h^2+\mu(r^2+h^2-a^2)\big).
\end{align*}
The choice of $\mu$ ensures $g_1(x)=g_2(x)=:G(p)$,
and $G(\theta)=U_X$.

\paragraph{Uniform estimates.}
We spell out the margins to avoid an assumption of exact symmetry.
Throughout $\theta\in[0.496,0.504]$, $\mu\in[0.987,1.013]$.
In particular $C_*>0$ since
$2h^2+\mu(r^2+h^2-a^2)\ge2(0.51)^2+
1.013(0.370^2+0.51^2-0.754^2)>0$.
For a fixed $p$ both $g_i$ are convex in $a$. By Cauchy--Schwarz,
\[
 a\ge\sqrt{0.51^2+0.746^2p^2}\ge a_*=0.41+0.44p,
\]
since $(0.41/0.51)^2+(0.44/0.746)^2<1$.
It suffices to check $a_*$ and $x$. At $a_*$ the expression for
$g_1$ decreases in $y$, so
\[
 g_1(a_*)\le -0.353404p^2+0.34852p+0.1681<0.2541 .
\]
The difference
$g_2(a_*)-g_1(a_*)=p(x-a_*)(\mu-1)(2-a_*-y-z)$
has absolute value below $0.0004$ by $0\le x-a_*<0.13$ and
$|2-a_*-y-z|<0.26$. As $h^2>0.2601$, only $G(p)$ can support
\eqref{gi}. Now
\[
 U_X-G(p)=(p-\theta)
 \big((2-y)(2x+y-2)+(1-p-\theta)y^2\big)\ge0 .
\]
For $p\ge0.51$ the right side is at least
$(p-0.504)(0.296-(p-0.496)0.569)$. This concave quadratic
exceeds $0.0017$ at both ends of $[0.51,0.75]$, contradicting
failure of~\eqref{hdrop} since $0.135e<0.0017$.

It remains to consider $\theta\le p<0.51$.
Write $w=w_0$ locally and $h_*=0.514-w$. We have
\[
 p(1-p)\ge0.2499,\qquad
 r\ge(0.5-w/1.246)(0.75-w)\ge0.375-1.11w,\qquad
 \mu\le1+3.23w .
\]
The last bound uses $\mu-1=2(z-y)/(2-x+y-z)$.
Since $r^2+h^2-a^2\le0$ and $a\ge r$, the factor
$2h+\mu(r^2+h^2-a^2)/h$ is increasing in $h$.
Thus $C_*\ge0.135-2.25w$, as follows from
\begin{align*}
 &0.2499(0.75-w)\Big[2h_*^2+(1+3.23w)
 \big((0.375-1.11w)^2+h_*^2-(0.75+w)^2\big)\Big]\\
 &\hspace{20mm}-(0.135-2.25w)h_*
 \ \ge\ 0.000090+0.088w-2.20w^2-w^4>0 .
\end{align*}
The last step is expansion on $[0,0.0032]$. This proves
\eqref{hdrop} in all cases, contradicting the assumed failure.

Finally $F_X$ is concave as an infimum of affine functions. At
each differentiability point its derivative is the distance $h$
of any minimizer from $X$. It is Lipschitz on this interval since
one may work in the bounded convex hull. Use the tangent line to
the square root at $h_0^2$ in~\eqref{hdrop} and integrate from
zero, with $F_X(0)=y$. This proves the proposition.
\end{proof}

\subsection{The complete tensor bound}
\begin{proof}[Proof of Lemma~\ref{price}]
Set
\[
 \delta_J=A-J-D/(2h_0),\qquad T_0=D^2/(h_0A),\qquad
 \mathcal E=\frac{\log\phi(U)}t-\tfrac34(2A+J) .
\]
We have $1.29999<\delta_J<1.30001$ and $2D/A<0.0105$.
If $\eta\ge1/4$, use the midpoints as auxiliary sites in
\eqref{Fcost} and $h\le1$ by distance convexity. This gives
$\mathcal E\le-A/4+0.75(A-J)+2D<0$.

For $\eta<1/4$, use~\eqref{side4} and the tangent line to
the square root at $h_0^2$ on both sides. Since
$-(y-3/4)-(z-3/4)=x-3/4+\eta$, their sum gives
\[
 \mathcal E\le
 2h_0D-\left(A-\frac{7D}{16h_0}\right)\eta
             -\delta_J(x-3/4).
\]
In fact the quadratic term in the sum of the two squared height
bounds is $\eta^2/2\le\eta/8$. By~\eqref{balanced}, for
$\eta\ge10^{-5}$ this upper bound is at most
$2h_0D-(A-14)\eta+1.30001\sqrt\eta<12.4788742$
by monotonicity on that interval.

When $\eta\le10^{-5}$, use Proposition~\ref{weighted} for both
coefficient tensors in~\eqref{Fcost}. The two negative quadratic
terms contribute $-(0.135-2.25w_0)T_0$ together. Since
$7D/(16h_0)+\delta_J+2.25T_0<14$, we obtain
\begin{align*}
 \mathcal E
 &\le2h_0D-0.135T_0-(A-14)\eta+(\delta_J+2.25T_0)\sqrt\eta\\
 &\le2h_0D-0.135T_0+
      \frac{(\delta_J+2.25T_0)^2}{4(A-14)}<12.4788742 .
\end{align*}
Taking the maximum over spectral points proves the bound.
\end{proof}

\section{The bucket test}\label{test}
Given a fixed bucket of at most $2^{bn+o(n)}$ points on
$S^{n-2}$, a \emph{signal} is a pair of distinct indices with inner
product $\rho$ satisfying $|\rho-1/3|\le10^{-12}$. We flag buckets
for full inspection. Put
\[
 m=\lceil bn/(Bt)\rceil,\quad w=tm,\quad
 g=2^{Aw}=q^m,\quad k=Jw/R,\quad P=2^{Jw},\quad
 h=\lceil2^{Hw}\rceil .
\]
Then $k$ is integral and the input has at most $2^{Bw+o(w)}$
points. All $o(w)$ terms below refer to $n\to\infty$ at fixed $t$.

\subsection{The inner product on the residual sphere}
Let $d'=n-1$, and use the polynomial and dimension of
Section~\ref{params} in dimension $d'$ at degree $k$, indicated by
a prime. Set
\[
 W(x,y)=\sqrt{N'_k}\,P'_k(\ip{x}{y}),\quad
 M_k=\binom{d'+k-1}k,\quad \gamma=2.718282 .
\]
The following facts will be used.
\begin{enumerate}
\item For fixed $x$ and uniform $y$, $\E W(x,y)^2=1$.
There are vectors $V_1(x),V_2(y)$ of length $P$ with
$W(x,y)=\ip{V_1(x)}{V_2(y)}$ for all large $n$.
Indeed $d'/k\to 2^R/\gamma=:a$ and
\[
 \frac{\log N'_k}k,\ \frac{\log M_k}k\longrightarrow
 (a+1)\log(a+1)-a\log a
 \in [R-0.00000010,R).
\]
This follows from Stirling and the bounds
$\log(\ee a)\le (a+1)\log(a+1)-a\log a\le\log(\ee(a+1))$.
The expansion of $P'_k$ in powers of the dot product uses at most
$(k+1)M_k\le P$ monomial coordinates for large $n$.
\item On a signal, successive ratios are at least $0.33333333$
by the same recurrence since $k/(d'-2)$ is tiny. Therefore
\begin{equation}\label{inner}
 \log W(x,y)/w\ge
 J/2+(J/R)\big(\log(0.33333333)-0.00000005\big)
\end{equation}
for large $n$, using the strict lower bound on the limiting rate.
\item For $|\ip{x}{y}|\le\lambda$ we have $|W(x,y)|^2\le2^{10w}$.
In fact the absolute recurrence is dominated by
$|P'_{j+1}|\le 2\lambda |P'_j|+[k/(d'-2)]|P'_{j-1}|$,
so $|P'_k|\le(2\lambda+\sqrt{k/(d'-2)})^k\le(3\lambda)^k$.
The result follows from $N'_k\le P$ and
$(J/R)\log(144\gamma BR/J)<10$.
\end{enumerate}

\subsection{Refining the groups}
Call a bucket \emph{quiet} if all absolute pair correlations are at
most $\lambda$. Define its truncated total squared weight and a
reference level by
\begin{equation}\label{energy}
 \mathcal W=\sum_{x\ne y}|W(x,y)|^2
             \one_{\{|\ip{x}{y}|\le\lambda\}},\qquad
 \mathcal W_0=2^{(2B+0.0000001)w}.
\end{equation}
The algorithm does not compute these quantities. Use stages with
$G=1,2,4,\dots,2^{\lceil6w\rceil}$. Continue to the next stage
only on a positive result, using fresh randomness at each stage.
Inspect a bucket in full only if every stage is positive.

\begin{lemma}\label{bucket}
For each $G$ there is a test costing at most $G^2 T$ operations,
where
\[
 T=2^{(3/2-0.000103/B)bn+o(n)} .
\]
On any fixed input containing a signal the stage is positive except
with probability at most $2^{-3n}$. On any fixed quiet input with
$\mathcal W\le G^2\mathcal W_0$ it is positive with probability
at most $2^{-3n}$, for sufficiently large $n$.
\end{lemma}

The last stage meets the weight condition on every quiet input
by $|W|^2\le2^{10w}$. Up to and including the first stage
meeting it, the cost is bounded by a geometric sum. Every
subsequent stage is reached with probability at most $2^{-3n}$.
Hence for a fixed quiet input the expected cost of the tests is
\begin{equation}\label{adaptive}
 O\big(T(1+\mathcal W/\mathcal W_0)\big)
\end{equation}
since $2^{12w+2-3n}=o(1)$. The probability of full inspection
is at most $2^{-3n}$. On an arbitrary input the tests cost at most
$O(2^{12w}T)$. The following sections prove Lemma~\ref{bucket}.

\subsection{Maps for one attempt}
Split the points independently into left and right with equal probabilities.
Draw two independent families of $m$ maps each with independent
standard Gaussian entries, shared by all points. Map each point
to $2m$ blocks of dimension $d=vt$. Retain it only if in every
block the squared norm divided by $d$ lies in
$[u-t^{-1/4},u+t^{-1/4}]$. Normalize the images of retained
points to unit vectors.
\begin{enumerate}
\item In the first family $A_i(x)$, each left point obtains a set
$\Sigma(x)\subseteq[q]^m$ of row labels, the Cartesian product of
its matching label sets in the $m$ blocks. On the right form the
weights $K^A_\sigma(y)=\prod_i K_{\sigma_i}(A_i(y))$.
\item Use the second family $B_i$ with the roles reversed, giving
column label sets $\mathcal T(y)$ on the right and
$K^B_\tau(x)=\prod_i K_{\tau_i}(B_i(x))$ on the left.
\end{enumerate}
Independently give each point one uniform sublabel in
$[G]$, shared by all of its memberships in this attempt. Each group
is refined by this sublabel. Use $I_\sigma$ and $J_\tau$ below for
the resulting groups with the sublabels suppressed in the notation.
Compute the scores for every pair of sublabels, with the original
directional weights.
A point with no label on its own side is discarded in this attempt.
Insert a point once in each corresponding group. Enumerate the
Cartesian products with polynomial delay, stopping immediately
on overflow. At most $2Ggh+1$ insertions are needed before
completion or overflow. In particular we need no upper bound
on the largest number of labels assigned to a single point.
Count this attempt as positive immediately if any row or column has more than $h$
points. Otherwise draw independent random signs $\xi_x$ for the
retained points and compute
\begin{equation}\label{score}
 C_{\sigma,\tau}=\sum_{x\in I_\sigma,\ y\in J_\tau}
 \xi_x\xi_y K^B_\tau(x) K^A_\sigma(y) W(x,y),
\end{equation}
with zero contributions from empty groups.

\paragraph{Decision rule.}
Set $A_*=2^{(J/2+8.3353704)w}$. Repeat the sign computation $c n$
times, rounding up, with all maps and labels fixed in the attempt.
Count the attempt as positive if any entry has magnitude at least $A_*/2$ in at least
one eighth of its repetitions. Use $\lceil 2^{0.062737w}\rceil$
independent attempts with new maps and partitions, and declare the stage positive if at least $\lceil 2^{0.0000005w}\rceil$ attempts are positive. The constant $c$ may be taken sufficiently
large to give error at most $2^{-5n}$ after union bounds over the
scores and attempts whenever the single-score probabilities are
at least $1/4$ or at most $1/32$, respectively.

\subsection{The probability of a useful projection}\label{tilt}
First consider a single point. In a block the probability of passing
the norm test is $2^{-(I+o_t(1))t}$ by the chi-squared density, where
\[
 I=\frac{v}{2\ln2}(u-1-\ln u),\qquad 2I=0.027926599\ldots .
\]
The norm and the direction are independent.
Let $X,Y$ denote the two raw images of the endpoints of a
signal in a block. Require both norm tests and
$|\ip{\widehat X}{\widehat Y}-r_0|\le t^{-1/4}$, where hats
indicate normalization. By the code property there is then a
matching label that gives the required directional score.
In one block the joint event has probability
$2^{-(C(\rho)+o_t(1))t}$ uniformly over the signal interval, where
\[
 C(\rho)=\frac{v}{\ln2}\left[
 \frac{u(1-\rho r_0)}{1-\rho^2}-1-\ln u
           -\frac12\ln\frac{1-r_0^2}{1-\rho^2}\right].
\]
Indeed for two independent standard Gaussian images the contribution
of the squared norms to the log probability divided by $t$ is
$-2I+o_t(1)$. The angular event contributes
$(v/2)\log(1-r_0^2)+o_t(1)$ by the one-coordinate sphere density.
To pass to correlated Gaussians multiply
the density by
\[
 (1-\rho^2)^{-d/2}\exp\left(
 \frac{2\rho\ip{X}{Y}-\rho^2(\norm X^2+\norm Y^2)}
 {2(1-\rho^2)}\right).
\]
This gives the stated expression.

\paragraph{Accounting for the tilt.}
Two families thin each group by a factor $2^{-2Iw}$ and cost
$2^{2C(\rho)w}$ in repetitions in the limiting calculation.
Compared with assigning just the first cap, a tangent bias of
$e_0$ would have cost about $E_0$ in each family, by the
one-coordinate density within the orthogonal sphere. The larger
code pays $1.5E$ in the leading tensor rate for the two families
together. The difference $2E_0-1.5E$ is positive. We do not
credit additional signal from multiple successful labels.

\paragraph{Detection of a signal.}
Numerically $2C(1/3)=0.062734196\ldots$ and
$2C(\rho)<0.0627345$ throughout the signal interval.
The latter follows also by $|C'(\rho)|<10^4$ there.
Combining~\eqref{targetK} and~\eqref{inner}, the log magnitude of
the signal coefficient in~\eqref{score} divided by $w$ is at least
\[
 J/2+12.12173520+2\log\xi+
      (J/R)(\log(0.33333333)-0.00000005)-o_t(1)>J/2+8.3353704 .
\]
The event, including separation into opposite sides, has
probability at least $2^{-1-2(C(\rho)+o_t(1))w}\ge2^{-0.062735w}$
in one attempt, for sufficiently large fixed $t$ and large $n$.

An overflow already makes the attempt positive. Otherwise choose
one successful row and column before drawing the signs. The
selected pair occurs exactly once in this entry. Fix all signs
except those on the selected pair. Its score is
$a\xi_x\xi_y+b'\xi_x+c'\xi_y+e$ with $|a|\ge A_*$. The mean
square over the four remaining choices is at least $A_*^2$.
At least one choice therefore crosses the threshold, regardless of
the other pairs in the bucket. Thus except for the sign-voting error each such attempt is positive.

\section{Uniform control of the background}\label{moments}
Fix a quiet bucket with $\mathcal W\le G^2\mathcal W_0$ and fix a
bipartition. Put $p=2^{36}$ and $p'=2p$. For any $j\le p'$
distinct points, one coordinate of their Gaussian images has
covariance their Gram matrix $D_j$ with eigenvalues in
$[1-p'\lambda,1+p'\lambda]$. On the event that all $j$ points pass
the norm tests, their joint density in the $2dm=2vw$ coordinates
per point is at most $2^{10^{-8}w}$ times the density for independent
images. Indeed $|\ln\det D_j|\le2jp'\lambda$ and
$\|D_j^{-1}-I\|_{\rm op}\le2p'\lambda$. The total squared norm on
this support is at most $4jvw$, giving log likelihood ratio at
most $6v(p')^2\lambda w/\ln 2<10^{-8}w$. No comparison is needed
for the full list.

\paragraph{One point.}
Fix one refined group on each side. In the independent image
model the probability of membership for a point on the correct
side is at most
\[
 q_*=\frac{2^{-(L+0.02792645)w}}{G}.
\]
This follows from the one-cap probability, the two families of norm
tests with $2I>0.02792645$, and the sublabel probability. The
direction used for the opposite label's harmonic is independent of
this membership event, since its norm is independent of its direction.
Thus the expected indicator times the squared directional weight is
also at most $q_*$. The weight squared is bounded by $2^{Dw}$.
Write $M_*\le2^{Bw+o(w)}$ for the number of points. Then
\[
 M_*q_*\le2^{(H-0.00000095)w+o(w)}/G .
\]

\paragraph{Occupancy.}
Expand the $p$-th moment of one group size. Each new point
contributes at most $M_*q_*$ after summing over indices, and a
repeated point costs one. The density comparison applies once per
term and the number of equality patterns is at most $p^p$.
Consequently the moment is at most
$2^{10^{-8}w}p^p\max(1,M_*q_*)^p\le 2^{p(H-0.0000003)w}$.

\paragraph{Total squared score coefficients.}
For a pair of refined groups consider
\[
 V=\sum_{x\in I_\sigma,\ y\in J_\tau}
  |K^B_\tau(x)|^2 |K^A_\sigma(y)|^2 |W(x,y)|^2 .
\]
Allow this expression even on overflow. Expand $V^p$ and fix the
equality pattern of the $2p$ endpoints. Apply the density comparison
once to the distinct points. For each distinct point keep its
membership and one squared directional weight, bounding each
additional occurrence by $2^{Dw}$. In the independent model each
retained factor has expectation at most $q_*$.

Read the edges in the order of the expansion. Conditional on the
indices already chosen, the sum of the new factors for an edge is
bounded as follows, according to the number of endpoints appearing
for the first time.
\[
\begin{array}{cl}
 2 & q_*^2\,\mathcal W\le 2^{(2H-0.0000018)w},\\
 1 & M_*q_*\,2^{(D+10)w},\\
 0 & 2^{(2D+10)w}.
\end{array}
\]
Indeed the last two bounds use $|W|^2\le2^{10w}$ and charge one
or two repeated endpoints. The bounds are uniform in the previous
choices, so they multiply by backward summation. The last two
rates are strictly below the first. With at most $(2p)^{2p}$
patterns we obtain
\[
 \E V^p\le2^{10^{-8}w}(2p)^{2p}2^{p(2H-0.0000018)w}
         \le 2^{p(2H-0.0000003)w}.
\]
Markov's inequality at levels $h$ for occupancy and $h^2$ for
$V$, followed by a union bound, gives failure probability at
most $2^{-w}$ in one attempt. Indeed there are $(gG)^2$ scores
and $2gG$ groups and $0.0000003p>2A+12+2$.

\paragraph{Scores.}
On the simultaneous good event there is no overflow and $V\le h^2$.
Given the maps, partition and sublabels, distinct sign products in
\eqref{score} are orthogonal even for pairs sharing an endpoint.
Thus $V$ is the variance of a centered score. Since $h/A_*\le
2^{-0.0000005w+o(w)}$, Chebyshev's inequality gives crossing probability
at most $1/32$ for large $n$.

\paragraph{Error amplification.}
On a quiet bucket satisfying the stage weight condition each attempt is positive
with probability at most $2^{-w}+2^{-5n}$. With a signal present
each attempt is positive with probability at least
$2^{-0.062735w}-2^{-5n}$. The attempts are independent.
A binomial tail bound at $\lceil 2^{0.0000005w}\rceil$ positive
attempts out of $\lceil2^{0.062737w}\rceil$ gives error
$\exp(-2^{\Omega(w)})$ in each case. This is below $2^{-3n}$
for large $n$ since $b$ is fixed. Early termination is possible
once the positive count reaches the threshold.

\section{Implementation and cost}\label{work}
Run the following calculation for each of the $G^2$ pairs of
sublabels, using the same maps and signs. The rates below are
per sublabel pair. For $a\in[F]^m$ write $f_a^B(x)=\prod_i f_{a_i}(B_i(x))$ and
define $f_a^A(y)$ analogously. Construct the following vectors
of length $P$ for all groups and multi-indices.
\[
 X_{\sigma,a}=\sum_{x\in I_\sigma}\xi_x f_a^B(x)V_1(x),\qquad
 Y_{\tau,a}=\sum_{y\in J_\tau}\xi_y f_a^A(y)V_2(y).
\]
Using $U^{\otimes m}$, take inner products across the last coordinate
and contract the feature index on each side against the coefficients
selected by the opposite label. In formulas, with
$c_{\sigma,a}=\prod_i c_{\sigma_i,a_i}$, the result is
\[
 \sum_{a,a'} c_{\tau,a}c_{\sigma,a'}
       \ip{X_{\sigma,a}}{Y_{\tau,a'}}= C_{\sigma,\tau}.
\]
There are only $g^2$ outputs. The coefficient selection and the
summation over feature indices are part of the tensor contraction.
The high moments used in the analysis are never computed.

\paragraph{Constructing the input.}
The code and all one-block coefficients are fixed constants.
For each power $j\le k$ in the expansion of $P'_k$, split the
monomials into two parts of degrees $\lfloor j/2\rfloor$ and
$\lceil j/2\rceil$. Both lists have length at most
$Q=\lceil 2^{(J/2+1)w}\rceil$, since their largest log rate is at
most $(J/(2R))(R+2)+o(1)$ by the binomial estimate used above.
For each monomial of degree $j$, fix one split of its multi-index
with those degrees. The corresponding entry of the outer product
is exactly the monomial. Use its multinomial coefficient and
the polynomial coefficient on one side after summation.
This realizes the two feature vectors of length $P$ by extracting
entries of the aggregated outer products. Coefficients and index
maps can be generated in polynomial time per coordinate.

Generate the half lists and directional features by successive
products. For each group, degree and feature index, aggregate
in batches of $Q$ points by square matrix multiplication of side
$Q$, padding the last batch. Square exponent $9/4+0.01$ suffices
by the all-ones case of the spectral constraint in
Section~\ref{rank}. Since $H>J/2+1$, the rate for these operations
including the $2gh$ possible memberships per sublabel pair, input formation and scanning the outputs is at most
\[
 \max\{A+H+J/2+1+D,\ A+D+H+1.26(J/2+1),\ 2A,\ A+D+J\}
 <5100 .
\]
Polynomial factors include the number of powers and the work of
applying the Gaussian maps.

\paragraph{Score calculation.}
By Lemma~\ref{price} and the definition of asymptotic rank,
choose a fixed power of $U$ with log rank per copy divided by $t$
less than $\tfrac34(2A+J)+12.478875$. Pad to a multiple of that power.
After eliminating dependent local coordinates of the fixed tensor,
each local dimension is bounded by the chosen rank. The compression
maps on the original input and decompression maps on the output
can be applied one factor at a time at the cost of the original
array lengths times a polynomial, with a fixed constant for local
map sizes. The three maps of the rank decomposition can likewise
be applied factor by factor, with intermediate array lengths at
most the corresponding power of the fixed rank. This accounts
for additions as well as products. The argument proves existence
of fixed maps and does not construct an efficient finite instance.

The score rate dominates construction. The repetition of signs
costs a polynomial factor. Including all attempts gives log cost
at most
\[
 \left(\tfrac34(2A+J)+12.478875+0.062737\right)w+o(n)
 \le(1.5B-0.000103)w+o(n),
\]
since $1.5(8.3632954-E)=12.54171645$. Substituting $w=bn/B+O(t)$
and charging $G^2$ copies proves Lemma~\ref{bucket}.

\section{From one bucket to SVP}\label{outer}
\paragraph{The filter parameters.}
We recall the band construction of \cite[Section 2]{gh}.
Choose filter latitude $\tau$ such that
$1-\tau^2=(3/4)2^{2b}$ with $b$ as in Theorem~\ref{main}. A band of vanishing width as in \cite{gh} at this
latitude has expected occupancy $M=2^{bn+o(n)}$. The joint cap probability
for a target pair, and hence the number of filters needed, give
\begin{equation}\label{filt}
 F_{\rm out}=2^{f(b)n+o(n)},\qquad
 f(b)=-\tfrac12\log_2(2^{2b}-1/3).
\end{equation}
Indeed, the squared radius left after fixing both scalar products is
$1-4\tau^2/3+o(1)$. The product codes of \cite{bdgl,gh} enumerate
memberships in expected time $(N+F_{\rm out}M)2^{o(n)}$. Removing the common
direction and normalizing leaves target correlation
$\rho_b=(1/2-\tau^2)/(1-\tau^2)+o(1)=1/3+O(b)+o(1)$.
For the vanishing band widths of \cite{gh}, the residual correlation
lies in the signal interval for all sufficiently large $n$. Define $\delta=0.000103/B$.
If the expected cost of all tests and inspections is at most
$F_{\rm out} T2^{o(n)}$, the time exponent is at most
\[
 \max\{\ell, f(b)+b, f(b)+(3/2-\delta)b\}
 \le \bd-\Delta_2 .
\]
Indeed $f(0)=\bd$, $f'(0)=-3/2$ and
$f''(b)=(2\ln 2)\,2^{2b}/(3(2^{2b}-1/3)^2)<2$ for $b\ge0$.
Here $b^2\le0.000002b/B$. We prove the required expectation next.

\paragraph{Coverage.}
Use the independently rotated padded product codes of
\cite[Section 2.3]{gh}. The band is $[\tau,\tau+\Delta_n]$ with
$\Delta_n=o(1)$ and $n\Delta_n$ dominating the logarithm of the
padding and the errors in the cap estimates. Each code covers a
fixed target in a common band with probability bounded below by
a constant. Taking sufficiently many independent codes, $O(n)$ in
total, covers all targets with high probability by a union bound.
There is no need to identify which band covers a target.

\subsection{From the original pair counts to bucket costs}
Let $M=N\Pr[\text{one uniform point is in the band}]$. Let $m_f$
be the occupancy of band $f$ and $\mathcal W_f$ its truncated
weight before any subdivision. Write $D_f(r)$ for the number of
ordered pairs there whose absolute residual correlation is at
least $r$. For $0\le r\le\lambda$ we claim
\begin{align}
 \E\sum_f D_f(r)
     &\le F_{\rm out}M^2 (1-r^2)^{n/2}2^{o(n)},\label{outerhist}\\
 \E\sum_f\mathcal W_f
     &\le F_{\rm out}M^2 2^{o(n)}.\label{outerenergy}
\end{align}
This only uses~\eqref{hist} and the uniform marginal distribution
of each center. In particular we need no independence of the points
inside a band.

Fix a pair with original correlation $a\in[0,0.51]$. The two
scalar products $\alpha,\beta$ with a uniform center have density
\[
 \frac{n-2}{2\pi\sqrt{1-a^2}}(1-Q)_+^{(n-4)/2},\qquad
 Q=\frac{\alpha^2+\beta^2-2a\alpha\beta}{1-a^2}.
\]
The residual correlation $s$ satisfies
\[
 s=\frac{a-\alpha\beta}{\sqrt{(1-\alpha^2)(1-\beta^2)}},
 \qquad
 (1-a^2)(1-Q)=(1-\alpha^2)(1-\beta^2)(1-s^2).
\]
On the band, $\alpha,\beta=\tau+o(1)$ and
\[
 \left|\frac{\partial s}{\partial\beta}\right|=
 \frac{|\beta a-\alpha|}{\sqrt{1-\alpha^2}\,(1-\beta^2)^{3/2}}
\]
is bounded below by a positive constant. Substitute $s$ for
$\beta$ at fixed $\alpha$. For a nonnegative function $\psi$ the
contribution of this pair at one center is bounded by
\[
 \E[\one_{\rm both\ in\ band}\psi(s)]
 \le \frac{\poly(n)(1-\tau^2)^{n-4}}{(1-a^2)^{(n-3)/2}}
       \int_{-1}^1\psi(s)(1-s^2)^{(n-4)/2}\,ds .
\]
For $\psi=\one_{\{|s|\ge r\}}$ the integral is at most
$2(1-r^2)^{(n-4)/2}$. For the truncated squared harmonic it
is at most two, by the exact second moment in dimension $n-1$.
Sum over the pairs in intervals of width $1/n$ in $[0,0.51]$.
In each interval the factor $(1-a^2)^{-(n-3)/2}$ cancels the
tail in~\eqref{hist} up to $2^{o(n)}$. Finally
$M^2=N^2(1-\tau^2)^n2^{o(n)}$.

Pairs outside this range cannot contribute to the truncated weight
because $|s|\le\lambda$ forces $a$ close to $1/4$. For $a<0$,
simultaneous membership implies projection at least $\sqrt2\tau$
on the normalized sum, or is impossible for antipodes. This costs
at most $(1-2\tau^2)^{n/2}2^{o(n)}$ per pair. For $a>0.51$ use
\eqref{hist} at $0.51$ and bound membership by a single cap.
Both bounds suffice since
\[
 \max\{1-2\tau^2,(1-0.51^2)(1-\tau^2)\}
       < (1-\tau^2)^2(1-\lambda^2).
\]
This proves~\eqref{outerhist} and~\eqref{outerenergy}, also when
\eqref{hist} only holds in expectation. The choice $0.51$ leaves
slack for pairs with inner product arbitrarily close to one.

\paragraph{Large buckets.}
We discard no bucket. Permute the $m_f$ points uniformly and split
them into chunks of size $K=\lceil M\rceil$, with the last chunk
possibly shorter. With one chunk use it directly. With $l\ge2$
chunks use the unions of every two distinct chunks as separate
inputs to the staged test. Each input has size at most $2K$.
There are $O(1+m_f^2/K^2)$ inputs, so their expected total number
is at most $F_{\rm out}2^{o(n)}$ by~\eqref{outerhist} at $r=0$,
since $\E\sum_f m_f=F_{\rm out}M$.

Every pair is present. Pairs in different chunks occur once.
A pair within a chunk occurs $l-1$ times, but the probability
of landing in the same chunk is at most $(K-1)/(m_f-1)$.
As $m_f>(l-1)K$, the expected multiplicity is at most two.
Thus~\eqref{outerhist} and~\eqref{outerenergy} continue to hold,
up to a factor two, when summed over the actual test inputs.
This randomization also controls exceptional pairs within a
single chunk that could affect many different tests.

\paragraph{Total expected time.}
By~\eqref{adaptive} and~\eqref{outerenergy}, the total expected
testing cost on quiet inputs is at most $F_{\rm out} T2^{o(n)}$
since $M^2/\mathcal W_0\le2^{o(n)}$. Each inspection checks
all pairs against the original target interval in
$O(K^2\poly(n))$ time. False positives on quiet inputs add a
negligible cost by the last stage guarantee. The expected number
of other inputs is at most
\[
 F_{\rm out}M^2(1-\lambda^2)^{n/2}2^{o(n)}
 \le F_{\rm out}2^{(2-8/\ln2)bn+o(n)} .
\]
Each costs at most $O(2^{12w}T+K^2\poly(n))\le2^{2bn+o(n)}$,
which suffices since $4<8/\ln2$. The work to generate and scan
the chunks fits the same budget. Union bound over all stages and
inputs, of which there are at most $\poly(n)F_{\rm out}(1+N^2)$,
gives simultaneous detection with high probability. Deduplicate
the reports by index. This proves the search assertion.

\paragraph{Heuristic passage to lattices.}
We assume a supply of $2^{\ell n+o(n)}$ distinct vectors in
comparable shells, initialization within the time bound, and
polynomially many shrinking rounds. We assume~\eqref{hist} on
their normalized directions in each round and sufficiently many
distinct useful differences to replenish the list. These
conditions are unproved for sieved lattice lists.

For two lengths with ratio
$u\in[1/2,1]$ (smaller over larger), the squared length of their
difference relative to the larger squared length is at most
$1-u(1-u)-2uc_1/n\le1-c_1/n$ in the target interval.
At the final radius we assume a shortest vector occurs as a difference
of two list entries \emph{both} of length
$(\sqrt{4/3}+o(1))\lambda_1$. These are assumptions about lattice
lists. The corresponding correlation is $5/8+o(1)$.
For a fixed conservative threshold of $3/5$ on this correlation,
ordinary spherical cap filters of height $1/2$ have subexponential
mean occupancy and need $(16/11)^{n/2+o(n)}$ centers, since
$1-2(1/2)^2/(1+3/5)=11/16$. For the full caps, the same
estimate as~\eqref{outerhist} at $r=0$ holds at latitude $1/2$.
Indeed a pair of correlation $a\in[0,0.51]$ must have projection
of the center on its normalized sum at least
$1/\sqrt{2(1+a)}$. The bound for each bin follows from
$(1-a^2)(1-1/(2(1+a)))=(3/4)^2-(a-1/4)^2$.
The two exterior ranges use the previous bounds. This
gives a subexponential expected number of comparisons per center.
Thus this final search has exponent
$\tfrac12\log(16/11)<\bd-\Delta_2$. One can keep the shortest
vector encountered and try this last search at each round.
This completes the heuristic part of the argument.

\section{Exact CVP with two lists}\label{cvp}

Let $\Lambda\subset\R^n$ be a full-rank lattice and let
$\mathbf t\in\R^n$ be the target. We seek a point $z_*\in\Lambda$
minimizing $\norm{z_*-\mathbf t}$. We use the adaptive sieve of
Laarhoven~\cite[Section 3, Algorithm 1]{laarhoven}, storing vectors
near the target as residuals. The two lists are
\[
 L_0\subseteq\Lambda,\qquad L_{\mathbf t}\subseteq\Lambda-\mathbf t .
\]
An entry $y$ of $L_{\mathbf t}$ represents the lattice point
$\mathbf t+y$. If $y=0$ we return $\mathbf t$ immediately.
We discard zero vectors in $L_0$ before normalization.

\begin{corollary}[Single-target CVP]\label{cor:cvp}
Assume the spectral results of Theorem~\ref{main}. Let $r$ be the
Gaussian heuristic radius, defined by
$\operatorname{vol}(B_r(0))=\det\Lambda$, and suppose
$d=\operatorname{dist}(\mathbf t,\Lambda)\le(1+o(1))r$.
Make the following list assumptions.
\begin{enumerate}
\item We can initialize both lists within the claimed time.
In each of polynomially many rounds the two lists have
$2^{\ell n+o(n)}$ entries each in a common shell $[s/2,s]$.
The reported pairs yield enough distinct differences to replenish
both lists as $s$ decreases.
\item In every round the normalized, labelled union
$L_0\sqcup L_{\mathbf t}$ satisfies~\eqref{hist}, with $N$ equal
to its total size. This includes pairs across the two lists.
\item In some round there are $x\in L_0$ and $y\in L_{\mathbf t}$
with $y-x=z_*-\mathbf t$ for a closest point $z_*$, and both
lengths are $(\sqrt{4/3}+o(1))r$.
\end{enumerate}
Under these assumptions the algorithm finds a closest lattice point
with high probability in expected time
\[
  2^{(\bd-\Delta_2)n+o(n)}
  = O\big((3/2-\varepsilon)^{n/2}\big),
  \qquad \varepsilon=2^{-8662}.
\]
\end{corollary}

\begin{proof}
Run the spherical search of Theorem~\ref{main} on the joint list
using fresh randomness in each round. Normalize only for the search.
Compute differences of the original vectors. The labels determine
which list to update, since
\[
 L_0-L_0\subseteq\Lambda,\qquad
 L_{\mathbf t}-L_{\mathbf t}\subseteq\Lambda,\qquad
 L_{\mathbf t}-L_0\subseteq\Lambda-\mathbf t .
\]
In particular a mixed pair is always oriented as $y-x$ with
$y\in L_{\mathbf t}$. The length estimate of Section~\ref{outer}
applies to all three types. The joint list still has size
$2^{\ell n+o(n)}$, so the search parameters and exponent are
unchanged. Recording the labels and routing the outputs cost
only polynomial work per reported pair.

In each round also run the final cap search of Section~\ref{outer}
on the union and examine the mixed pairs. For the pair in the
third assumption the cosine law gives
\[
 \frac{\ip{x}{y}}{\norm{x}\norm{y}}
 =\frac{\norm{x}^2+\norm{y}^2-d^2}{2\norm{x}\norm{y}}
 \ge \frac58-o(1)>\frac35 .
\]
The search thus finds such a pair with high probability. Its
expected time exponent is $\tfrac12\log(16/11)<\bd-\Delta_2$
by the joint pair bound. Return $\mathbf t+y-x$ for a mixed pair
minimizing $\norm{y-x}$ among all those examined. Every candidate
belongs to $\Lambda$, and the pair in the third assumption attains distance
$d$. A union bound over the rounds preserves high probability,
and the polynomial number of searches preserves the exponent.
\end{proof}

\paragraph{Why a mixed representation is plausible.}
Let $e=z_*-\mathbf t$ and $R_*=\sqrt{4/3}\,r$. Before restricting
to the actual lists, representations $e=y-x$ with both lengths
at most $R_*$ correspond to
$x\in\Lambda\cap B_{R_*}(0)\cap B_{R_*}(-e)$.
For $d=(1+o(1))r$ the Gaussian heuristic estimates the count by
\[
 \frac{\operatorname{vol}(B_{R_*}(0)\cap B_{R_*}(-e))}
      {\det\Lambda}
 =2^{o(n)}\left(\frac{R_*^2-d^2/4}{r^2}\right)^{n/2}
 =(13/12)^{n/2+o(n)} .
\]
The volume estimate follows by slicing perpendicular to $e$.
The largest section has radius $\sqrt{R_*^2-d^2/4}$, and a slab
of width $r/n$ about that section has the same exponential rate.
This calculation motivates the third assumption. It gives no
guarantee that the sieve retains an optimal pair. Likewise, separate
bounds on the two lists need not control their mixed pairs, especially
when $\mathbf t$ lies very close to $\Lambda$. The corollary concerns
a single target under the stated assumptions and gives no worst-case
or amortized query bound.

\section{A one-stage variant with Chebyshev polynomials}\label{variant}
This construction has a uniform background guarantee on each
quiet input using just one stage. It needs no estimate of the
form~\eqref{outerenergy}. Use sublabel count one throughout. Here $G$ denotes a random matrix.
Keep the labels, both directional families,
and all rates except the bucket density. Set
\begin{equation}\label{chebb}
 b'=\tfrac98\,2^{-R},\qquad \lambda'=\sqrt{7b'/2},\qquad
 \Delta_2'=0.000101\, b'/B>2^{-8678}.
\end{equation}
Use $b'$ instead of $b$ in the definition of $m$ and the filter
latitude. Quietness now requires only that the absolute pair
correlations be at most $\lambda'$. We first suppress small
correlations with a Chebyshev polynomial. This costs a few extra
bits of feature dimension per $w$. We compress the aggregated
features to recover the original inner dimension before applying
the main tensor.

\subsection{Polynomial and random projection}
Write $T_j$ for the Chebyshev polynomial of the first kind.
For $k=Jw/R\ge1$ put
\[
 p_k(s)=2(\lambda'/2)^k T_k(s/\lambda')
       =\sum_{j=0}^k a_j s^j,\qquad
 S_k=\sum_j|a_j|.
\]
Thus $p_0=2$, $p_1=s$ and $p_{i+1}=s p_i-(\lambda')^2 p_{i-1}/4$.
Set $c=(\lambda')^2/4$. We have
\begin{align}
 1\le S_k&\le 2(1+c)^k,\qquad
 \sqrt P\,\sup_{|s|\le\lambda'} |p_k(s)|
               \le 2(\sqrt{63/64})^k,\label{chebsmall}\\
 \sum_{j=0}^k |a_j|(\lambda')^j&\le2(2\lambda')^k .
 \label{abspoly}
\end{align}
The lower bound follows from monicity. The two coefficient bounds
follow by induction from the absolute recurrence, and the interval
bound uses $P=2^{Rk}$ and $|T_k|\le1$ on $[-1,1]$.
For any signal $\rho$ the recurrence gives
$p_k(\rho)\ge(0.333333332)^k$ by induction on successive ratios,
including $p_1/p_0=\rho/2$ only as the initial value for bounding
$p_2/p_1$. Here $c<10^{-100}$ and $|\rho-1/3|\le10^{-12}$.

Use unit feature vectors $U_1(x),U_2(y)$ with
$\ip{U_1(x)}{U_2(y)}=p_k(\ip{x}{y})/S_k$. For degree $j$
use the normalized symmetric tensor power, whose coordinate at
multi-index $\alpha$ is $\sqrt{j!/\alpha!}\,x^\alpha$.
Scale both sides by $\sqrt{|a_j|/S_k}$ and put the sign of $a_j$
on the first side. Then the inner product on two second-side
vectors, or two first-side vectors, uses the absolute coefficients.
Denote the dimension by $P_{\rm amb}$. With $d'=n-1$,
\begin{equation}\label{ambient4}
 P_{\rm amb}\le(k+1)\binom{d'+k-1}k \le 2^{2370w}
\end{equation}
for large $n$. Indeed $d'/k\to8BR2^R/(9J)$ and the limiting
log rate is at most
$(J/R)\log(\ee(1+8BR2^R/(9J)))<2370$.

For each attempt choose a fresh standard Gaussian matrix
$G\in\R^{P\times P_{\rm amb}}$ independent of the directional maps. Use
\[
 W(x,y)=\frac{\ip{GU_1(x)}{GU_2(y)}}{\sqrt P}.
\]
On a signal its mean is at least
$\frac12\sqrt P\,(0.333333332/(1+c))^k$ and its variance
is at most two by the Gaussian fourth moment. Chebyshev's
inequality therefore gives $W(x,y)\ge\sqrt P\,(0.33333333)^k$
with probability tending to one. This suffices for~\eqref{inner},
with the same rate of successful attempts.

\subsection{Background moments on a fixed list}
In this variant all points of a quiet bucket are fixed.
Use the same moment order $p$ as in Section~\ref{moments}.
We work on the event that the projected squared norms of all
first- and second-side vectors are at most $(1+10^{-8})P$. This
event fails with probability $\exp(-\Omega(P))$ after a union
bound by the chi-squared tail. It is an event for the proof only.

For each ordered pair with distinct endpoints, condition on
$X=GU_1(x)$ and put $\nu=\norm X^2/P$. Writing
$b_{xy}=\ip{U_1(x)}{U_2(y)}$, the conditional law of $W(x,y)$
is Gaussian with mean $\sqrt P\,\nu b_{xy}$ and variance
$\nu(1-b_{xy}^2)$. In each nonnegative term we can retain only the
restriction $\nu\le1+10^{-8}$ from the norm event. On this set the
mean is $o(1)$ by~\eqref{chebsmall} and the variance is at most
two. Thus the $2p$-th absolute moment times the norm event
indicator is bounded in expectation by a constant depending only
on $p$. By H\"older the same constant bounds
\[
 \E\left[\one_{\rm norm\ event}\prod_{i=1}^p |W(x_i,y_i)|^2\right]
\]
for every sequence of $p$ pairs, including repeated endpoints
and repeated pairs. No independence between these factors is needed.

The directional families are independent of this calculation.
Apply the variance moment expansion of Section~\ref{moments}
with every squared inner weight replaced by one and the constant
above in front. In the two-new-endpoint case the total weight is
at most $M_*^2$ and in the other cases the factor $2^{10w}$ can
be dropped. Add the probability of failure of the norm event once.
The same voting and union bounds hold.

\subsection{Cost and heuristic assumptions}
The Gaussian matrix $G$ is applied \emph{after} aggregating signed vectors
of length $P_{\rm amb}$ for all groups and directional feature indices.
Divide one compressed side by $\sqrt P$. For the half-degree lists use side length
$Q'=\lceil 2^{1186w}\rceil$, since the log rate is at most
$(J/(2R))\log(\ee(1+16BR2^R/(9J)))<1186$.
The construction rate is bounded by
\[
 \max\{A+H+1186+D,\ A+D+H+1.26\cdot1186,\ A+D+2370\}<5100.
\]
There are at most $2^{(A+D)w}$ aggregate columns on each side.
Pad and block the matrix multiplication into squares of side $P$,
using square exponent $2.2501$. The rate for compression,
including reading and generating $G$, is at most
\[
 A+D+2370+0.2501J<5352<
            \tfrac34(2A+J)+12.478875 .
\]
This accounts for both the number of columns and the extra
polynomial dimension. In particular the random projection is not
performed separately for every list entry.

Use the same random chunking and~\eqref{outerhist}, with $b'$
and $\lambda'$ in place of $b$ and $\lambda$. The expected number
of inputs with an exceptional pair is at most
$F_{\rm out}2^{(2-1.75/\ln2)b'n+o(n)}$. Hence their inspection
exponent is at most $f(b')+(4-1.75/\ln2)b'<f(b')+1.48b'$,
which suffices for~\eqref{chebb}. The remaining assumptions on
lattice lists are as in Section~\ref{outer}. This proves the
second assertion on the saving.

\clearpage
\section{Size and origin of the improvement}
Here are the rates for the spherical kernel after subtracting the
common term $3(2A+J)/4$ for time.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Quantity & Bits per unit of $w$\\
\midrule
Guaranteed log signal beyond $J/2$ & $8.3353704$\\
Lower bound for thinning of each point & $0.02792645$\\
Input rate beyond $L+J/2$ & $8.3632954$\\
Redundancy cost $1.5E$ & $0.00322665$\\
Available time budget after redundancy & $12.54171645$\\
Coefficient tensors, including fixed rank allowance & $12.478875$\\
Repetition cost & $0.062737$\\
Remaining margin & $0.00010445$\\
\bottomrule
\end{tabular}
\end{center}
The base term for the two coefficient tensors is $2h_0D\approx12.494799$
with the estimate using auxiliary sites on the sides, even if
we disregard the price drift. The weighted estimate reduces this
by about $0.01592$. In addition, the limiting gain from overlapping
labels compared with paying for the same angular event by
repetition is $2E_0-1.5E\approx0.0010754$. Each of these exceeds
the final margin by itself. The argument does not decrease the
leading coefficient $h_0$ in the limit $D/A\to0$. Its geometric
gain is a second-order term.

With the stated allowances, the following are the values
of $\log_2\Delta_2$ and $\log_2\Delta_2^\prime$ for the two bounds.
For a numerical reference the earlier $R=8877$ choices give savings
$0.000101\gamma R\,2^{-R}/2477.18331$ and
$0.000101\cdot 2^{-R-22}/3736.003655$, respectively.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Estimate & Direct sphere kernel & Uniform one-stage test\\
\midrule
Earlier estimates ($R=8877$) & $-8886.9893$ & $-8924.1406$\\
Present estimates ($R=8653$) & $-8662.9593$ & $-8677.9047$\\
\bottomrule
\end{tabular}
\end{center}
The ratios of savings are about $2^{224.03}$ and $2^{246.24}$, respectively.
A factor two in just the leading running-time terms relative to
the baseline would still require dimension of order $2^{8663}$.
This gives no practical crossover estimate. The real arithmetic
bound relies on existence of fixed tensor algorithms and asserts
no finite-precision complexity or worst-case lattice guarantee.

The main test requires only the pair counts~\eqref{hist} to bound
the average cost of its stages. The one-stage test has a different
advantage. For that test one could replace~\eqref{hist} in a sieve
model by a bound on the number of inputs and on the number with
a single exceptional pair or more, together with the separate
bound for the final search. Neither version requires the empirical
distribution of every row of a harmonic kernel to concentrate.

The companion script \texttt{check\_sign\_svp\_v5.py} reproduces
the rate calculations, checks the geometric inequalities, and
tests small exact instances of the polynomial and tensor identities.
These tests do not certify the external results or the lattice model.

\clearpage
\appendix
\section{The loss on an independent inner product}\label{xybound}
This section isolates the $XY$ inner product from the directional
weights. The relevant measure of a score of magnitude at least $G$
on a fraction $\delta$ of targets is $G\delta^{2/3}$. Indeed, a time
budget proportional to $G^{3/2}$ divided by the repetition cost
$1/\delta$ is $(G\delta^{2/3})^{3/2}$. We bound this quantity even
for nonlinear features and signed or complex scores.

\begin{proposition}\label{xyineq}
Let $\gamma$ be standard Gaussian measure on $\R^d$ and let $\mu$
be the joint Gaussian law of two such vectors with cross covariance
$\rho I_d$, where $\rho=1/3$. Suppose $T$ has separation rank at most
$P$, meaning $T(x,y)=\sum_{j=1}^P f_j(x)g_j(y)$ with square-integrable
features, and $\norm{T}_{L^2(\gamma\otimes\gamma)}=1$.
For every even integer $s\ge6$,
\begin{equation}\label{xyfinite}
 G\,\mu\{|T|\ge G\}^{2/3}
 \ \le\ \norm{T}_{L^{3/2}(\mu)}
 \ \le\ P^{1/2-1/s}\exp(2d\,3^{-s}/s)\qquad (G>0).
\end{equation}
\end{proposition}
\begin{proof}
The first inequality follows by integration. For the second,
take any bounded $Q$ with $\norm{Q}_{L^3(\mu)}\le1$ and let $V$ be
the integral operator on $L^2(\gamma)$ with kernel
$|Q|\,d\mu/d(\gamma\otimes\gamma)$. This kernel is square-integrable
by Gaussian integration. The operator with $|Q|$ replaced by $Q$
has Schatten $s$-norm at most that of $V$, by expanding the even
trace moment and taking absolute values. Schatten H\"older and the
rank bound on $T$ give
\[
 \left|\int T\overline Q\,d\mu\right|
 \le \norm{T}_{S_{s/(s-1)}}\norm{V}_{S_s}
 \le P^{1/2-1/s}\norm{V}_{S_s}.
\]
It suffices by duality to bound $\operatorname{tr}(VV^*)^{s/2}$.
This trace integrates the product of the kernels around an $s$-cycle
against $\gamma^{\otimes s}$, reversing every other edge.

\paragraph{Choice of a Gaussian law on the cycle.}
Use scalar covariance matrices below, implicitly tensored with $I_d$.
Write $A$ for the adjacency matrix of the cycle and $B_i$ for the
map selecting the ordered endpoints of edge $i$. Choose
$r\in[\rho,\rho+2\rho^{s-1}]$ solving
\[
 3r-1=(3-r)r^{s-1}.
\]
The left side starts below the right side and ends above it since
$(r/\rho)^{s-1}\le\exp(2(s-1)\rho^{s-2})<2$ throughout.
Put
\[
 z=\frac{r+r^{s-1}}{1+r^s},\qquad v=\frac{1-\rho}{1-z},
 \qquad C_{ij}=v\,\frac{r^{|i-j|}+r^{s-|i-j|}}{1+r^s},
 \qquad \Sigma=B_iCB_i^\top=v\begin{pmatrix}1&z\\z&1\end{pmatrix}.
\]
Multiplication by the cyclic tridiagonal matrix and substitution of
the equation for $r$ give
\begin{align}
 C^{-1}
 &=\frac{1+r^s}{v(1-r^2)(1-r^s)}\big((1+r^2)I-rA\big)
 =\frac{2I-A}{4}+\frac13\sum_i B_i^\top\Sigma^{-1}B_i .
 \label{xycov}
\end{align}
In particular $C$ is positive definite. The determinant of
$(1+r^2)I-rA$ is $(1-r^s)^2$ by factoring it using the cyclic
shift and its transpose.

Write $\nu_M$ for the centered Gaussian law with covariance
$M\otimes I_d$. Set $g=|Q|(d\mu/d\nu_\Sigma)^{1/3}$, so that
$\int g^3\,d\nu_\Sigma\le1$. Inserting the densities into the
cycle integral gives
\[
 \norm{V}_{S_s}^s=\Phi^d\,\E_{X\sim\nu_C}\prod_i g(B_iX),
 \qquad
 \Phi=\frac{(\det C)^{1/2}}
 {(1-\rho^2)^{s/3}(\det\Sigma)^{s/6}}.
\]
Indeed each edge contributes the density of $\mu$ to power $2/3$
and that of $\nu_\Sigma$ to power $1/3$, and each vertex divides
by the density of $\gamma$. The precision matrix is exactly the
last expression in~\eqref{xycov}.

\paragraph{Gaussian H\"older inequality.}
The expectation is at most $(\int g^3\,d\nu_\Sigma)^{s/3}$.
For completeness, write
$P_t f(x)=\E f(\ee^{-t}x+\sqrt{1-\ee^{-2t}}\,Z)$ with
$Z\sim\nu_\Sigma$, and $h=(P_tg^3)^{1/3}$.
For smooth bounded $g$ bounded away from zero with bounded derivatives,
differentiate $\E_{\nu_C}\prod_i h(B_iX)$.
With $u_i=\nabla\ln h(B_iX)$ denoting the gradient in the edge variables,
the derivative is
\[
 \E_{\nu_C}\left[\prod_i h(B_iX)
 \left(3\sum_i u_i^\top\Sigma u_i-
 \left\|\sum_i B_i^\top u_i\right\|_C^2\right)\right],
 \qquad \|a\|_C^2=a^\top C a .
\]
This follows from $\partial_t P_t f=\mathcal L_\Sigma P_t f$,
where $\mathcal L_M f=\operatorname{tr}(M\nabla^2f)-x^\top\nabla f$,
and $\E_{\nu_C}\mathcal L_C(\prod_i h(B_iX))=0$ by integration by
parts. The derivative is nonnegative by~\eqref{xycov}, since
$2I-A$ is positive semidefinite and hence the map
$a\mapsto(\Sigma^{-1/2}B_i C^{1/2}a)_i$ has norm at most $\sqrt3$.
Let $t$ tend to infinity. Approximation in $L^3$ and Fatou's lemma
extend the inequality to nonnegative measurable $g$.

\paragraph{The determinant factor.}
Using~\eqref{xycov} and $1\pm z=(1\pm r)(1\pm r^{s-1})/(1+r^s)$
yields
\[
 \Phi^{6/s}
 =\frac{(1-r)(1+r)^2}{(1-\rho)(1+\rho)^2}
 \frac{(1-r^s)^{3-6/s}}
 {(1-r^{s-1})(1-r^{2s-2})}.
\]
The first factor is at most one since $(1-r)(1+r)^2$ is maximized
on $[0,1]$ at $r=1/3$. Put $x=r^{s-1}$.
Using $-\ln(1-x)\le x+x^2$ and $-\ln(1-x^2)\le2x^2$ for
$0\le x\le1/2$ gives the cancellation
\[
 6\ln\Phi/s\le -(3-6/s)r^s+x+3x^2\le6r^s/s+3x^2
\]
since $3r\ge1$. Now $r^s\le3^{-s}\exp(2s\,3^{2-s})$,
$x\le2\cdot3^{1-s}$ and $2s\,3^{2-s}\le12/81$.
Thus $\ln\Phi\le2\cdot3^{-s}$, proving~\eqref{xyfinite}.
For use below, the same computation gives
$\ln\Phi\le1.00001\cdot3^{-s}$ for $s\ge100$. Indeed after division
by $3^{-s}$ the upper bound is at most
$\exp(2s\,3^{2-s})+2s\,3^{2-s}$.
\end{proof}

\paragraph{Asymptotic consequence.}
Let $a=(\log P)/d>0$ tend to zero and put $D=\log(1/a)$.
Choose the smallest even $s$ at least $(D+\log D)/\log 3$.
Then $d\,3^{-s}\le(\log P)/D$, so for an absolute constant $C_0$,
\[
 \log\norm{T}_{L^{3/2}(\mu)}
 \le \tfrac12\log P-\frac{(\log 3)\log P}{D+\log D+C_0} .
\]
For $k$ independent blocks of dimension $2^R$ we have $d=k2^R$
and $P=2^{kR}$, hence $D+\log D=R+o(1)$ as $R$ tends to infinity.
The loss from $(\log P)/2$ is at least $(\log 3-O(1/R))k$.
The product of the $k$ normalized directional inner products,
each scaled by $2^{R/2}$, attains this bound up to $O(k/R)$ bits.
Its background second moment is one, and its target mean is
$[2^{R/2}(\rho+O(2^{-R/2}))]^k$ by the second moments of the
empirical covariance and variances on each block.
This limits the benefit of replacing just the independent inner
product at fixed dimension and rank. It gives no lower bound for
the full bucket test or for SVP.

\paragraph{Spherical targets.}
A kernel on two unit spheres lifts to the Gaussian model by normalizing
each argument, preserving rank and the independent second moment.
Suppose the target law is rotation invariant and its inner product
$u$ has density at most $d^{O(1)}$ supported on
$|u-\rho|=O(a)$. The same logarithmic upper bound holds with an
additional $O(da^2+\log d)$ term. Indeed under $\mu$ the density
of $u$ is at least
\[
 d^{-O(1)}\exp\left\{d\left(
 \tfrac12\ln\frac{1-u^2}{1-\rho^2}
 +\frac{\rho u-\rho^2}{1-\rho^2}\right)\right\}
 \ \ge\ d^{-O(1)}\exp(-O(da^2)).
\]
For the first inequality restrict the independent Gaussian radii to
$[\sqrt d,\sqrt d+1/\sqrt d]$, of polynomially small probability,
and multiply the independent angle density proportional to
$(1-u^2)^{(d-3)/2}$ by the Gaussian likelihood ratio there.
The exponent in parentheses and its derivative vanish at $\rho$.
Conditional on $u$ the two directional laws coincide, which proves
the comparison. The extra cost is $o((\log P)/D^2)$
if $(\log P)/(\log d)^3$ tends to infinity.

\subsection{How far can a better inner kernel take this calculation?}

To make the numerical comparison precise, fix $v,L,E,J,u,r_0,s_0$
and retain the two independent directional tests of
Section~\ref{tilt} in their limiting rate calculation as $t\to\infty$.
Keep the charge for their coefficient tensors, even rounding it
\emph{down} to $12.478873$. Allow an arbitrary bucket rate $b_1>0$
in the range of the outer filter, with $w=b_1n/B+o(n)$ and variable
input rate $B$. Give the test the full gain $3b_1/2$ from the
linear part of the outer estimate. Drop all slack for construction,
concentration, rounding and sign trials.

Allow a possibly random scalar kernel $T$, independent of the two
families, of separation rank at most $2^{Jw+o(w)}$ on the residual
sphere, with independent uniform second moment at most one, averaged
over its randomness. Suppose it contributes magnitude at least $G$
with probability at least $\delta$ on every fixed pair in the signal
interval. Charge a factor $1/\delta$ for obtaining that event.
We keep the same rule for sizing the groups, in which the guaranteed
signal pays for the group size after thinning. Thus this comparison
concerns the performance certificate, including its uniform guarantee
and second-moment normalization. It does not bound tests that use
the data jointly to design the inner kernel or change this rule.
The guarantee covers $|\rho-1/3|\le10^{-12}$. A guarantee confined
to a smaller interval shifted away from $1/3$ would need a separate
comparison.

\begin{corollary}\label{twice}
In this comparison the saving in the global exponent is at most
$0.000159\,b/B_0<2\Delta_2$, where $B_0=3568.8344657$ and $b$ is
the bucket rate in Theorem~\ref{main}.
\end{corollary}
\begin{proof}
First bound the limiting log directional score $d_K$ per unit of
$w$ from the two families together. For this comparison
use the directional guarantee at $s_0$, including the limiting
case of the code construction. We only credit one label per
family at this guaranteed level, as in the main calculation.
With $s=s_0$,
write $a=(1/s^2-1)/(v+1)$ and $c=1/((v+1)s^2)$.
The recurrence gives $R_j\le s$ and then
$R_j\le s(1-a(j-1)/t)$. Substituting once more using
$1/(1-y)\ge1+y$ gives
\[
 R_{j+1}\le s\left(1-a\,\frac jt
                       \left(1+c\frac{j-1}t\right)\right).
\]
 Using $\ln(1-y)\le-y-y^2/2$ and
passing to a Riemann sum gives
\[
 d_K\le D+2\left(\log s_0-\frac{a/2+ac/3+a^2/6}{\ln 2}\right).
\]
At $\rho=1/3$ the net available margin before the inner loss is
\[
 \mathcal A=\tfrac32(d_K+2I-E)-2C(1/3)-12.478873<0.649898 .
\]
Indeed the allowed input rate is at most
$L+d_K+2I+(\log G)/w$. Subtracting the tensor cost,
directional trials and inner trials from $3B/2$ therefore leaves
at most
\[
 \mathcal A+\frac32\left(\frac{\log(G\delta^{2/3})}{w}-\frac J2\right)+o(1).
\]
The same calculation holds in the limit of correlations approaching
$1/3$. It charges the common repetition budget for the specified
projection event and the independent inner success.

Lift the sphere kernel by normalizing Gaussian inputs as above.
The Gaussian law with correlation $1/3$ puts $1-o(1)$ probability
in the fixed signal interval. Apply~\eqref{xyfinite} with the
sharper constant $1.00001$, averaging the $3/2$ power over kernel
randomness and using Jensen on its independent second moment.
Consequently, for any even $m_0\ge100$,
\[
 \log(G\delta^{2/3})\le
 (1/2-1/m_0)Jw+\frac{1.00001\,n\,3^{-m_0}}{m_0\ln 2}+o(n).
\]
Put $x=(b_1/B)/(b/B_0)$ and recall $\gamma=2.718282$. Multiplying the local margin by $b_1/B$
and dividing by $b/B_0$ bounds the global saving in these units by
\[
 \left(0.649898-\frac{3J}{2m_0}\right)x+
 \frac{1.500015\,J\,2^R}{\gamma R\,m_0\,3^{m_0}\ln2}.
\]
For $m_0=5458,5460$ the respective upper bounds, rounded outwards,
are $-0.000049x+0.000193$ and $0.000189x+0.000022$.
Taking $80\%$ of the first and $20\%$ of the second gives a negative
coefficient of $x$ and constant $0.0001588$. This proves the claim.
\end{proof}
The conclusion is specific to the fixed projection parameters,
the guaranteed label score, the chosen tensor charge and the stated use of a scalar kernel.
Other lattice sieves fall outside its scope.

\end{document}